\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={When a new bond weakens a spin glass correlation},pdfauthor={Yan Ru Pei},pdfkeywords={Ising spin glass, squared correlations, Gaussian disorder, hazard rate, correlation inequalities}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\av}[1]{\langle #1\rangle}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\atanh}{atanh}

\title{When a new bond weakens a spin glass correlation}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 22, 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25545356}{doi:10.5281/zenodo.25545356}}
\begin{document}
\maketitle
\begin{abstract}
On a cycle with independent standard Gaussian Ising couplings, add an independent bond of the same law between opposite vertices. For two interior sites equally far along the two arms, the disorder average of the squared spin correlation increases at high temperature and decreases at low positive temperature. This includes the middle bond of two adjacent squares. For symmetric disorder whose magnitude has a bounded continuously differentiable density positive on the open half-line, we compute the first low-temperature correction by separating two kinds of near degeneracy. When the bond magnitude has a bounded, positive, continuously differentiable, nonincreasing density, a nonconstant increasing hazard rate gives a loss and a nonconstant decreasing hazard rate gives a gain. Exponential magnitudes cancel the leading change. We also construct smooth increasing hazards that give a gain when the density restriction is dropped.
\end{abstract}

\section{A comparison at fixed temperature}

Can restoring a missing Gaussian bond lower the squared correlation of two other spins, on average? Consider the perimeter of two adjacent squares with free boundary conditions. Measure the correlation between the two outer corners on the top row. At sufficiently low positive temperature, restoring the shared edge lowers the mean square even when all seven bonds have the same Gaussian law. At high temperature the sign reverses.

More generally, join two poles by two internally disjoint paths of length $n\ge2$. On each path mark the vertex at distance $k$ along the path from the first pole, with $1\le k<n$. Write $F$ for the product of the two marked spins and $T$ for the product of the pole spins. Give spins $\sigma_v\in\{-1,1\}$ the zero-field Gibbs weight
\[
 \exp\left(\beta\sum_{e=uv}J_e\sigma_u\sigma_v+\beta r ZT\right).
\]
The sum runs over the cycle. The $J_e$ and $Z$ are independent copies of a symmetric random variable $J$. The chord strength is $r\ge0$, so $r=0$ deletes the chord and $r=1$ restores it with the common law. Set
\[
 Q_r(\beta)=\E\big[\av{F}_r^2\big],
\]
where the thermal mean is squared before taking the disorder average.

\begin{theorem}\label{main}
Fix $n,k$ as above and $0\le r_1<r_2<\infty$.
If $0<v=\E J^2<\infty$, then as $\beta\downarrow0$,
\begin{equation}\label{high}
 Q_{r_2}(\beta)-Q_{r_1}(\beta)
 =2(r_2^2-r_1^2)v^{n+1}\beta^{2n+2}+o(\beta^{2n+2}).
\end{equation}
For the low-temperature statements assume that $|J|$ has a bounded $C^1$ density $f$ on $[0,\infty)$, positive on $(0,\infty)$. Write
\[
 S(x)=\Prob(|J|>x),\qquad \lambda(x)=\frac{f(x)}{S(x)} .
\]
The limit $L=\lim_{\beta\to\infty}\beta(Q_{r_2}(\beta)-Q_{r_1}(\beta))$ exists, with no moment condition.
\begin{enumerate}
\item If the hazard rate $\lambda$ is nondecreasing and nonconstant, and $fS^{n-1}$ is nonincreasing, then $L<0$. In particular this holds for standard Gaussian bonds.
\item If $\lambda$ is nonincreasing and nonconstant, then $L>0$.
\item If $\lambda$ is constant, then $L=0$.
\end{enumerate}
For each fixed $n$, there also exist strictly increasing smooth hazards giving $L>0$ for $r_1=0$, $r_2=1$.
\end{theorem}

The density condition in the first case holds whenever $f$ is nonincreasing. Its role is to ensure that translating the signed weakest bond of one arm moves mass out of centered intervals. The hazard enters separately. With the pole product fixed, a near tie between weak bonds on opposite sides of a marked site can change $F$. A near tie between the two values of the pole product can also change $F$. When the two contributions are added, the derivative of their combined weight is proportional to $\lambda'$.

\paragraph{Earlier comparisons.}
Contucci and Lebowitz asked about the sign of mixed derivatives of the pressure, the expected log partition function, with respect to distinct interaction strengths \cite[arXiv \S3, (3.34)]{CL}. For the nearest-neighbor chain with periodic boundary conditions and symmetric couplings, Contucci and Unguendoli proved that this derivative is negative for any two distinct bonds \cite[arXiv Proposition~1.2]{CU}. On the two squares, Contucci, Unguendoli and Vernia obtained a sign change for the mixed response of the two top edges with fair binary couplings \cite[arXiv pp.~3--5, (0.6)]{CUV}. They also reported numerical oscillations with box size for a nearest-neighbor energy observable with Gaussian and binary couplings \cite[arXiv (0.7), Figs.~1--2]{CUV}. Okuyama and Ohzeki gave an upper bound on the mixed response for symmetric laws and studied the binary example numerically \cite[Corollary~4.3, Remark~4.4 and Fig.~1]{OO}.

For the squared correlation itself, Pei \cite[\S1.7, Proposition~1.19 and Route warning~1.20, p.~12]{P} computed the binary comparison for $n=3$, $k=1$ and noted its persistence under small changes of the law. That discussion left the Gaussian example open. Theorem~\ref{main} gives the Gaussian comparison and identifies how the low-temperature sign depends on the law. We derive the two asymptotics below and then give the consequence for the Gaussian pressure. Joint concavity in the interaction variances \cite[Theorem~1]{V} permits mixed entries of either sign.

\section{High temperature}

At fixed cycle disorder put $a=\av{F}_0$, $b=\av{FT}_0$, $c=\av{T}_0$. For $t=\tanh(\beta r Z)$ the new mean is $(a+tb)/(1+tc)$, by expanding the chord weight. Pairing $Z$ with $-Z$, the increment in the square becomes
\begin{equation}\label{pair}
 D=\frac{t^2(b^2-4abc+3a^2c^2)+t^4c^2(b^2-a^2c^2)}
 {(1-t^2c^2)^2}.
\end{equation}

For each of the three spin products take an edge set whose odd-degree vertices are exactly its spin sites. On a cycle there are two complementary choices, since the only even subgraphs are the empty and full cycle. If $u,w$ are the respective products of $\tanh(\beta J_e)$, the mean is $(u+w)/(1+uw)$. Indeed, expanding each edge factor up to a constant as $1+\sigma_i\sigma_j\tanh(\beta J_e)$ and summing over spins retains exactly the required parities. The absolute mean is at most $|u|+|w|$. For opposite signs it is even at most $\max(|u|,|w|)$.

For $c$ the two choices are the two arms. For $b$ they are the first $k$ edges of one arm and the last $n-k$ of the other, and the complementary selection. Thus $b,c=O(\beta^n)$ pointwise, $a\to0$ and $\beta^{-n}b\to B$, the sum of the products of the $J_e$ over the two choices for $b$. By independence and centering $\E B^2=2v^n$.

Here is a tail estimate that avoids higher moments. On $|tc|\le1/2$, the absolute value of $\beta^{-2n-2}D$ is bounded by a constant times
\[
 r^2 Z^2\sum_{A}\prod_{e\in A} J_e^2 ,
\]
where $A$ runs through the four choices for $b,c$. This follows from \eqref{pair}, $|a|\le1$ and $|\tanh x|\le |x|$. On $|tc|>1/2$, the chord has $|t|>1/2$ and some entire arm has $|\tanh(\beta J_e)|>1/4$ on every edge. For each fixed $d>0$, $\Prob(|J|>d/\beta)=o(\beta^2)$ by integrability of $J^2$. Independence makes the exceptional probability $o(\beta^{2n+2})$ for fixed $r>0$, and $|D|\le1$. Dominated convergence on the first event gives the scaled limit $\E[r^2Z^2B^2]=2r^2 v^{n+1}$. Subtracting the two increments from deletion proves \eqref{high}.

\section{Two sources of low-temperature fluctuations}

Let $X$ be the smallest magnitude on one arm multiplied by the product of all its bond signs. Its density is
\[
 h(x)=\frac n2 f(|x|)S(|x|)^{n-1},\qquad x\in\R.
\]
Write $h_r$ for the density of $X+rZ$, including $h_0=h$. Both densities are even. Signed minima and comparisons of mass in centered intervals also enter the study of hierarchical spin glasses \cite[pp.~5--7]{MK}. Here the observable involves the interior of each arm, so it matters \emph{where} the minimum occurs.

\begin{proposition}\label{ties}
Under the density assumptions of Theorem~\ref{main}, for each fixed $r\ge0$,
\begin{align}
 Q_r(\beta)&=1-\frac{C_r}{\beta}+o(\beta^{-1}),&
 C_r&=2k(n-k)\,\E W(|X+rZ|),\label{low}\\
 W(y)&=\int_0^y f(x)^2 S(x)^{n-2}\,dx+\frac{2}{n^2}h(y)
 \qquad (y\ge0).\label{W}
\end{align}
\end{proposition}

\begin{proof}
For a segment of $m$ edges define
\[
 U_\beta=\frac1\beta\atanh\left(\prod_e\tanh(\beta J_e)\right).
\]
Summing out its internal spins gives a weight proportional to $\exp(\beta U_\beta s)$ for endpoint product $s$, by the same parity expansion as above. If $x$ is the smallest magnitude on the segment, then
\begin{equation}\label{gap}
 0\le\beta(x-|U_\beta|)\le\tfrac12\log m.
\end{equation}
Indeed, putting $q_e=e^{-2\beta|J_e|}$, one has
\[
 e^{-2\beta|U_\beta|}=\tanh\left(\sum_e\atanh q_e\right)
 \in [\max_e q_e,\ \textstyle\sum_e q_e].
\]
The identity follows by taking logarithms of the product of absolute hyperbolic tangents, and the upper bound follows by the addition formula. When all other magnitudes exceed $x$ by at least $\delta>0$, the ratio to $\max_e q_e$ is at most $1+(m-1)e^{-2\beta\delta}$. Hence the left-hand difference in \eqref{gap} tends to zero even if $x$ varies with $\beta$. The sign of $U_\beta$ is the product of the signs on the segment.

On arm $i=1,2$ let $U_{i,\beta},V_{i,\beta},X_{i,\beta}$ be the effective couplings for the first $k$ edges, the remaining edges and the whole arm. Let $X_i$ be the signed minimum on that arm. Conditional on $T=s$, the two marked spins relative to the first pole are independent, with respective means
\[
 m_{is}=\tanh\big(\beta(U_{i,\beta}+sV_{i,\beta})\big).
\]
This follows by fixing the first pole to $+1$ by spin-flip symmetry and summing each segment. Put $m_s=m_{1s}m_{2s}$ and
\[
 Y_\beta=rZ+X_{1,\beta}+X_{2,\beta},\qquad
 p_s=\Prob_{\rm Gibbs}(T=s)=\tfrac12(1+s\tanh(\beta Y_\beta)).
\]
Conditional variance gives the exact identity
\begin{equation}\label{var}
 1-\av F_r^2=\sum_{s=\pm1}p_s(1-m_s^2)
 +\sech^2(\beta Y_\beta)\frac{(m_+-m_-)^2}{4}.
\end{equation}
In the integrals below we partition each minimum by its location. We retain all other magnitudes as integration variables with their original densities and impose the ordering by indicators. Signs are independent fair coins. This parametrization lets us move a minimum by order $\beta^{-1}$ without assuming any uniform gap to the other bonds.

\paragraph{Fluctuations at fixed pole product.}
Write $d_{is}=1-m_{is}^2$. Then $1-m_s^2=d_{1s}+d_{2s}-d_{1s}d_{2s}$. For one arm let $x,y$ be the two segment minima. By \eqref{gap}, $d_{is}$ is bounded by a constant depending on $n$ times $e^{-2\beta(x+y)}$ if the two fields add and $e^{-2\beta|x-y|}$ if they oppose. The minima have independent bounded densities, so the first bound integrates to $O(\beta^{-2})$ and the second to $O(\beta^{-1})$. Independence of the arms and $p_s\le1$ now make the product term negligible after multiplication by $\beta$.

For a given arm and signs there is one opposing value of $s$, the negative of the arm sign product. Set $y=x+t/\beta$. The Jacobian removes the factor $\beta$, and we extend by zero where the ordering fails or $y<0$. The rescaled integral is dominated by a constant times $f(x)e^{-2|t|}$ times the remaining probability densities, since $f(y)$ is bounded. For almost every limiting configuration with $x>0$, the other magnitudes on these segments are strictly above $x$ on the ordering region. Thus $d_{is}\to\sech^2 t$ by the refined bound after \eqref{gap}. The effective coupling of the whole arm tends to $-sx$ even at this tie, by \eqref{gap}. Consequently $p_s$ tends to the indicator of $s(rZ+X_j)>x$ for the other arm $j$. Equality has zero probability, also when $r=0$.

The average of this indicator is $\int_x^\infty h_r(z)\,dz$. There are $k(n-k)$ pairs of minimum locations, and the remaining $n-2$ magnitudes on this arm give $S(x)^{n-2}$. Integrating $\sech^2 t$ gives two. Summing over the two arms, dominated convergence therefore gives the following contribution to $C_r$,
\begin{equation}\label{part1}
 4k(n-k)\int_0^\infty f(x)^2S(x)^{n-2}
 \left(\int_x^\infty h_r(z)\,dz\right)dx.
\end{equation}

\paragraph{Fluctuations of the pole product.}
For the second term in \eqref{var}, integrate in the signed minimum $X_1$ of the first arm, substituting
\[
 X_1=-rZ-X_2+t/\beta .
\]
For each fixed index and sign pattern we impose its sign and ordering restrictions. Again the Jacobian cancels $\beta$. By \eqref{gap}, $|\beta Y_\beta-t|\le\log n$, so boundedness of $f$ gives an integrable majorant proportional to $e^{-2|t|}$ times the remaining densities. The limiting value $-rZ-X_2$ is nonzero almost surely. The ordering boundaries have measure zero, and on the limiting region both arms have unique minima almost everywhere. The refined estimate thus yields $\beta Y_\beta\to t$.

If the minimum on an arm is among its first $k$ edges, then $|U_{i,\beta}|<|V_{i,\beta}|$ eventually, with a positive limiting gap. The limiting sign of $m_{is}$ then changes with $s$. If the minimum is later, the sign stays fixed. In both cases $|m_{is}|\to1$. Thus the squared difference divided by four in \eqref{var} tends to the indicator that exactly one of the two minima lies in the first $k$ edges.

For each signed value $u$, each index contributes the same density $h(u)/n$ after summing signs and integrating the other magnitudes on that arm. The substitution constrains only the signed values. Hence the fraction of index pairs contributing is $2k(n-k)/n^2$. Integrating in $t$ and then over the remaining variables yields
\[
 2\,\frac{2k(n-k)}{n^2}\,\E h(-rZ-X_2)
 =\frac{4k(n-k)}{n^2}\int_{\R}h(z)h_r(z)\,dz .
\]
Combining this with \eqref{part1} by interchanging the two integrals there and using evenness proves \eqref{low}--\eqref{W}.
\end{proof}

\section{The sign and the density hypothesis}

Differentiating \eqref{W} and using $S'=-f$ gives
\begin{equation}\label{der}
 W'(y)=\frac1n S(y)^{n-2}\big(f(y)^2+S(y)f'(y)\big)
       =\frac1n S(y)^n\lambda'(y).
\end{equation}
The two contributions in \eqref{var} are essential here. The integral in \eqref{W} alone would always be increasing.

Suppose $fS^{n-1}$ is nonincreasing. For $y>0$, the function $H_y(a)=\Prob(|X+a|\le y)$ is even and has derivative $h(y+a)-h(y-a)\le0$ for $a>0$. It is positive at zero and tends to zero at infinity. Consequently $H_y(r_1 z)>H_y(r_2 z)$ on some open interval of positive $z$. Otherwise iteration of the dilation by $r_1/r_2$ would give $H_y(a)=H_y(0)$ for every $a>0$. Since $|Z|$ has positive density there,
\[
 \Prob(|X+r_1Z|\le y)>\Prob(|X+r_2Z|\le y)\qquad(y>0).
\]
For monotone $\lambda$, the bounded function $W$ is monotone by \eqref{der}. Integrating $W'$ against the two tail probabilities shows that $\E W(|X+rZ|)$ strictly increases with $r$ for nonconstant nondecreasing $\lambda$, and strictly decreases for nonconstant nonincreasing $\lambda$. In the latter case $f=\lambda S$ is itself decreasing, so the density hypothesis holds automatically. By \eqref{low}, $L=C_{r_1}-C_{r_2}$. For constant hazard $q$, $W\equiv q/n$ and $C_r=2k(n-k)q/n$ for every $r$. This settles only the term of order $\beta^{-1}$ in the exponential case.

For a standard Gaussian, $f(y)=\sqrt{2/\pi}\,e^{-y^2/2}$ and
\[
 S(y)^2\lambda'(y)=f(y)\big(f(y)-yS(y)\big)>0,
 \qquad f(y)=\int_y^\infty x f(x)\,dx.
\]
For a gain at both ends of the temperature range, take $S(y)=(e^{-y}+e^{-2y})/2$. Its hazard is $1+1/(e^y+1)$, strictly decreasing. The condition on $fS^{n-1}$ also allows some densities increasing near zero. For example, define a law by $\lambda(y)=1+\tfrac32(1-e^{-y})$ and $S(y)=\exp(-\int_0^y\lambda(x)\,dx)$. Then $f'(0)=1/2$, but $(fS^{n-1})'=S^n(\lambda'-n\lambda^2)<0$.

\paragraph{An increasing hazard with a gain.}
To prove the last assertion of Theorem~\ref{main}, define magnitude laws by
\[
 \lambda_m(y)=\frac{1}{1+e^{m(1-y)}},\qquad
 S_m(y)=\exp\left(-\int_0^y\lambda_m(x)\,dx\right),\qquad
 f_m=\lambda_m S_m,\quad m=1,2,\ldots .
\]
Each has strictly increasing hazard and $f_m(y)\le e^{-(y-1)_+/2}$, where $u_+=\max(u,0)$. In particular all moments exist. Away from $y=1$, the densities converge to that of one plus a unit exponential, and $S_m(y)\to e^{-(y-1)_+}$. Let $W_m$ denote \eqref{W} for this law. For $0\le y<1$ its limit is zero. For $y>1$ the limit is
\[
 \int_1^y e^{-n(x-1)}\,dx+\frac{e^{-n(y-1)}}{n}=\frac1n.
\]
The $W_m$ are uniformly bounded by $1+1/n$. Their expectations in \eqref{low} converge by dominated convergence in the original magnitudes and signs, using the displayed envelope for each density. The exceptional arguments equal to one form a null set for both $r=0,1$.

Write $X_*,Z_*$ for the independent signed minimum and chord under the limiting law. Then
\[
 \lim_{m\to\infty}(C_{0,m}-C_{1,m})
 =\frac{2k(n-k)}{n}\Prob(|X_*+Z_*|<1)>0.
\]
Indeed $|X_*|>1$ almost surely, whereas the two magnitudes can both lie in $(1,3/2)$ with opposite signs. Here $C_{r,m}$ denotes the coefficient for law $m$. Thus for each fixed $n$ we may fix $m$ sufficiently large before taking the low-temperature limit. The increase of the hazard alone leaves room for either sign.

\section{A consequence for Gaussian interactions}

\begin{corollary}
For finite zero-field Ising systems with independent centered Gaussian interactions, the mixed pressure derivative with respect to two distinct positive interaction strengths can have either sign. This occurs on the cycle above with the pole chord and a further interaction between the two marked sites.
\end{corollary}

\begin{proof}
Use dimensionless strengths. In the Gaussian model let $b$ multiply $ZT$ and add $aGF$ to the exponent, with $G$ an independent standard Gaussian. Keep the cycle strengths equal to $\beta$. Write $P(a,b)$ for the expected log partition function and $Q(a,b)$ for the mean square of the thermal mean of $F$. Gaussian integration by parts gives
\[
 \partial_a P=\E[G\av F]=a(1-Q(a,b)),\qquad
 \partial_b\partial_a P=-a\,\partial_b Q(a,b).
\]
All derivatives here pass through the expectation since spin moments are bounded and differentiation introduces at most polynomial factors in the Gaussians. At $a=0$, $Q(0,\beta)-Q(0,0)=Q_1(\beta)-Q_0(\beta)$. Choose separately a sufficiently large and a sufficiently small positive $\beta$. In each case the strict sign persists for small $a>0$ by continuity. The mean value theorem in $b\in[0,\beta]$ gives a positive mixed derivative somewhere in the first case and a negative one in the second.
\end{proof}

For Gaussian couplings the negative sign was already known on the periodic chain \cite{CU}. The positive sign comes from the loss at low temperature.

The same signs hold in the variance coordinates $a^2,b^2$, since the mixed derivative in strengths is $4ab$ times the corresponding variance derivative. The argument leaves the location of each intermediate strength unspecified. The edge comparison concerns two graphs at a common temperature. Monotonicity with temperature on one graph and comparisons between nested boxes are separate questions.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run numerical checks of the identities, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}